\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\entry}[3]{\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\secx}[3]{\Needspace{7\baselineskip}\section*{#1.\texorpdfstring{\enspace}{ }#2}\label{#3}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The exact competitive ratio for fractional online hypergraph matching}}
\title[Fractional online hypergraph matching]{The exact competitive ratio for fractional online hypergraph matching}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{December 2026}
\usepackage{tikz}
\definecolor{inkfig}{HTML}{14374E}
\definecolor{gainfig}{HTML}{037B77}
\definecolor{cutfig}{HTML}{AD4C25}
\hypersetup{pdftitle={The exact competitive ratio for fractional online hypergraph matching},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
In the adversarial edge arrival model with irrevocable fractional assignments, we determine the optimal competitive ratio for each maximum edge size \(r\). For \(r\ge3\) it is \(rz/(z+r-1)^2\), where \(z>r-1\) solves \((z+r-1)(z-1)=rz\log z\). The guarantee holds for a polymatroid of resource capacities. The converse holds even for \(r\)-partite uniform hypergraphs, integral offline competitors and a player who may see the full list before choosing one assignment to serve every prefix. For fixed \(r\ge3\), knowing the list improves the optimal worst-case guarantee by an explicit positive constant times \(1/\log^2 N\) to leading order, with \(N\) vertices per part. The online gain over the limiting constant is only \(O_r(N^{-2/3})\), even with the length and the existence of a perfect matching known. We also prove a sharp maximal inequality for dependent supermartingales. For rewards learned only after allocation we give a conditional price test on finite trees and determine the optimal ratio for arbitrary nonlinear rewards between two specified linear payments when the floors form a convex schedule.
\end{abstract}
\maketitle

\Needspace{6\baselineskip}\section*{Contents}
{\small\setlength{\parindent}{0pt}
\entry{results}{1}{Two information models and one constant}
\entry{algorithm}{2}{Pricing an arrival}
\entry{packing}{3}{Submodular capacities, maximal inequalities and future rewards}
\entry{orders}{4}{The price integral for a whole list}
\entry{limit}{5}{The sharp finite-size upper bound on the loss}
\entry{hard}{6}{Forcing the coefficient with integral matchings}
\entry{information}{7}{How much is the list worth in advance?}
\entry{uncertainty}{8}{Nonlinear rewards revealed after allocation}
\entry{fractional}{9}{A one-pass certificate with a finite price table}
\entry{slope}{10}{Joint fitting with a correction chosen after observation}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\Needspace{11\baselineskip}\section*{Table of results}
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.15}
\noindent\begin{tabularx}{\linewidth}{@{}L{.237\linewidth}>{\raggedright\arraybackslash}X L{.218\linewidth}@{}}
\toprule Hypotheses & Conclusion & Statement and proof\\ \midrule
At most \(r\) vertices per arrival & Exact ratio against fractional or integral optimum. The upper example is uniform and partite. & \hyperref[A]{Theorem A}\newline\proofloc{Ap}{Algorithm}, \proofloc{Ac}{converse}\\
List known in advance & Sharp finite-size correction in inverse squared log size for \(r\ge3\). & \hyperref[B]{Theorem B}\newline\proofloc{Bp}{First bound}, \proofloc{Bc}{reverse}\\
Known length and perfect matching & The online gain is at most \(O_r(N^{-2/3})\). The advantage of seeing the list has a sharp coefficient. & \hyperref[online]{Theorem B$'$}\newline\proofloc{onlineproof}{Proof}\\
Unknown terminal reward & Sharp ratio under a convex schedule of guaranteed payments, even for nonconvex rewards. & \hyperref[mixed]{Theorem F}\newline\proofloc{mixedproof}{Proof}\\
Polymatroidal capacity & The same one-pass fraction holds under all the subset constraints together. & \hyperref[C]{Theorem C}\newline\proofloc{Cp}{Proof}\\
Nonnegative supermartingales & Sharp maximal inequality for selecting disjoint events recognized at different times. & \hyperref[maximal]{Theorem D}\newline\proofloc{maxproof}{Proof}\\
Later concave rewards & Necessary and sufficient conditional price test on every finite decision tree. & \hyperref[tree]{Theorem E}\newline\proofloc{treeproof}{Proof}\\
Arbitrary finite tables with local witnesses & One dependence pattern pays for every later threshold. & \hyperref[cor]{Corollary 1}\newline\proofloc{corp}{Proof}\\
Unit vertex capacities & A discrete update gives an explicit certificate without real logarithms in the update. & \hyperref[D]{Proposition 2}\newline\proofloc{Dp}{Proof}\\
Common fit with \(b\) free coefficients & At most \(2(b+1)\) records witness a violation. Four suffice for a single slope. & \hyperref[fit]{Proposition 3}\newline\proofloc{fitp}{Proof}\\
\bottomrule\end{tabularx}\endgroup
\section*{Introduction}
A request simultaneously uses several resources. As requests arrive, the amount assigned to each must be chosen before the next arrival. What fraction of a matching chosen at the end can one keep? A related problem is to give the entire ordered list to the planner and require a single allocation whose restriction to \emph{every} prefix is competitive. We show that the two optimal constants agree. Their rates of approach differ.

The upper bound on performance comes from a probability problem. Give every vertex a nonnegative price. Offer the tuples in order of decreasing sum of prices. Integrating the separate matching sizes over the price thresholds counts the advantage of choosing a new allocation at each threshold. The exact obstruction turns out to be the same quantity that calibrates the harmonic mean of dependent \(p\)-values.

\secx{1}{Two information models and one constant}{results}
A list \(e_1,\ldots,e_m\) of nonempty hyperedges is presented in adversarial order. An allocation \(x\ge0\) satisfies \(\sum_{e\ni i}x_e\le1\) at each vertex. Its value at prefix \(j\) is \(X_j=\sum_{h\le j}x_{e_h}\). Repeated offers may be indexed separately. Denote the largest fractional prefix value by \(P_j\) and the largest integral matching size by \(I_j\). In the online model the decision at arrival is irrevocable and the stopping time is unknown. The competitive guarantee is a pure multiplicative bound at every finite input. In the second model the list is known and one allocation must have this guarantee at all prefixes.

For \(r\ge2\) put
\[
 b=1-(r-1)a,\qquad C(a)=\frac{\log(b/a)}{1-ra},\qquad
 C_r=\inf_{0<a<1/r} C(a),\qquad c_r=1/C_r .                     \tag{1}
\]
Set \(c_1=1\). For \(r=2\) the infimum is two at the limiting endpoint. For \(r\ge3\), write \(a_*\) for the minimizer and \(b_*=1-(r-1)a_*\).

\newpage \place{A}\startresult{Theorem A}
For each \(r\) a deterministic online algorithm achieves \(X_j\ge c_r P_j\) for all \(j\). No larger fraction works in general, even if the assignment may be chosen after seeing the full list, comparisons are only to \(I_j\), and the edges use exactly one vertex from each of \(r\) equal parts. This upper bound on the guarantee holds for randomized algorithms in expectation, including against oblivious inputs.
\end{statement}

To evaluate the constant write \(z=b/a\). Then
\[
       C_r=\inf_{z>1}\frac{(z+r-1)\log z}{z-1}.
\]
The derivative has the sign of \((z+r-1)(z-1)/z-r\log z\), whose derivative is \((z-1)(z-r+1)/z^2\). For \(r>2\) its unique zero \(z_r>1\) therefore exceeds \(r-1\), and
\[
 a_*=\frac{1}{z_r+r-1},\qquad
 C_r=\frac{(z_r+r-1)^2}{r z_r}
     =\log r+\log\log r+1+o(1).
\]
The expansion follows first by bracketing \(z_r\) between \(r\log r/2\) and \(2r\log r\) for large \(r\), then substituting twice in the equation for \(z_r\).
\[
\begin{array}{c|rrrrrr}
 r&2&3&4&10&100&1000\\ \hline
 c_r\ \text{(rounded)}&.500000&.364213&.310680&.219309&.134072&.098905
\end{array}
\]
Let \(R^{\rm frac}_r(N)\) be the infimum over ordered \(r\)-partite \(r\)-uniform lists with \(N\) vertices per part of \(\max_x\min_j X_j/P_j\). Define \(R^{\rm int}_r(N)\) by replacing \(P_j\) with \(I_j\), retaining the fractional planner. Omit empty prefixes.

\place{B}\startresult{Theorem B}
Fix \(r\ge3\). For either choice of denominator, with natural logarithms,
\[
 \boxed{\displaystyle
 R_r(N)=c_r+\frac{4\pi^2 K_r+o(1)}{\log^2 N},\qquad
 K_r=\frac{(1-ra_*)(1-2(r-1)a_*)}{8}>0 .}                         \tag{2}
\]
The lower bound also holds for arbitrary edges of size at most \(r\) on at most \(rN\) vertices. The upper construction uses initial segments of an ordering by sums of individual vertex prices.
\end{statement}

Write \(O_r^{\rm frac}(N),O_r^{\rm int}(N)\) for the corresponding optimal online guarantees against an oblivious adversary, allowing randomized assignments in expectation. The number of vertices may be known in advance. For each \(N\) the online rule can depend on \(N\), and the adversary chooses the input independently of the random bits of the rule. We allow repeated edge offers.

\place{online}\startresult{Theorem B$'$}
For fixed \(r\ge3\) and either benchmark there are constants \(u_r,v_r>0\) such that for all sufficiently large \(N\),
\[
        c_r+\frac{u_r}{N}\le O_r(N)\le c_r+\frac{v_r}{N^{2/3}} .
\]
The upper bound holds even if the length is given and a perfect matching is promised, with performance measured at the end alone. In particular,
\[
                  R_r(N)-O_r(N)\sim\frac{4\pi^2K_r}{\log^2 N}.
\]
\end{statement}
The limiting constants agree. The first correction for the planner measures precisely the leading value of knowing the list. The proof for the online player will use prices that are allowed to fluctuate randomly, subject to a conditional expectation inequality.

\smallheading{Previous results.}
Tr\"obst and Udwani~\cite[Theorems 4--5]{TU} obtained the asymptotic \( (1+o(1))/\log r\) in the fractional edge arrival problem. The final paragraph of their \S6 asks for a tight nonasymptotic bound in the fractional problem. Theorem A answers that question. Their price is exponential. We use a shifted exponential with optimized parameter and match it by a different obstruction. The polymatroid levels are related to the submodular water levels of Hathcock, Jin, Patton, Sarkar and Zlatin~\cite{HJPSZ}. They consider a different arrival model with a partition on the arriving side. For ordinary graphs Wajc~\cite{Wajc} proves a \(1/2+\Theta(1/n)\) finite correction for online fractional matching on \(n\) vertices. We make no claim of a new graph constant. Weighted arrivals with free disposal and irrevocable integral online matching are different problems.

Kesselheim, Molinaro, Patton and Singla~\cite[Definition 3.8 and Theorem 3.9]{KMPS} use posterior information to treat allocation to agents with a concave objective having diminishing returns. Theorem E below prices simultaneous resource constraints along each path, with arbitrary concave terminal rewards. The proof uses linear programming and minimax. Pricing the information constraints is also related to information relaxation in stochastic control~\cite{BSS}. The fixed ratio in Theorem A concerns unit rewards.

The scalar constant in (1) is Vovk and Wang's harmonic mean factor~\cite[Proposition 9]{VW}. The one-probability sharpness input below is Blanchet, Lam, Liu and Wang~\cite[Proposition 2, formula (15)]{BLLW}. In the author's earlier threshold comparison the same constant governs the choice of a dependence law, and \(K_r\) governs a pointwise improvement as the tested probability vanishes. Here the online direction, the integral matching adversary and the finite-interval coefficient in (2) require additional arguments. All steps apart from the stated scalar input and standard finite-dimensional duality are given below.

\secx{2}{Pricing an arrival}{algorithm}
\place{Ap}
For \(r\ge3\) set \(a=a_*,\ d=1-ra,\ C=C_r\), and define
\[
 p(x)=\frac a d\big(e^{Cdx}-1\big),\qquad
 p(0)=0,\quad p(1)=1,\quad p'(x)=C(a+d p(x)).
                                                                    \tag{3}
\]
For \(r=2\) take \(p(x)=x\), with \(a=1/2,d=0,C=2\). For \(r=1\) take every available singleton up to capacity.

Let \(\ell_i\) be the load already used at vertex \(i\). When \(e\) arrives, increase its allocation until \(\sum_{i\in e}p(\ell_i)=1\), doing nothing if the sum was already at least one. No load can cross one before this stopping test. In unit capacities the calculation takes one pass over the incident vertices in each of two directions. For \(z=z_r\), put \(v_i=z^{\ell_i}\). At a positive update all \(v_i\), \(i\in e\), are multiplied by
\[
               g=\frac{z-1+|e|}{\sum_{i\in e}v_i},\qquad
               x_e=\log_z g .                                     \tag{4}
\]
Use \(g=1\) when the quotient is smaller. For \(r=2\) the positive increment is \((1-\sum_{i\in e}\ell_i)/|e|\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.1cm,y=.68cm,font=\small]
\node[anchor=west,text=inkfig] at (-.16,3.9) {Load at each vertex};
\foreach \a/\u in {0/0,0.25/{1/4},.5/{1/2}}{
\pgfmathsetmacro\h{3-4*\a}
\fill[black!6] (0,\h-.18) rectangle (1,\h+.18);
\fill[inkfig] (0,\h-.18) rectangle (\a,\h+.18);
\fill[gainfig] (\a,\h-.18) rectangle (\a+.18577,\h+.18);
\node[left] at (0,\h) {$\u$};
}
\draw[<->,gainfig] (.5,.5)--node[below]{$x_e$}(.68577,.5);
\draw[inkfig] (1,.7)--(1,3.3);
\node[anchor=west,text=inkfig] at (1.28,3.9) {Sum of prices};
\foreach \a/\b/\h/\l in {0.16265/.53601/2.8/before,.43067/1/1.35/after}{
\fill[black!6] (1.52,\h-.28) rectangle (2.52,\h+.28);
\fill[inkfig] (1.52,\h-.28) rectangle (1.52+\a,\h+.28);
\fill[gainfig] (1.52+\a,\h-.28) rectangle (1.52+\b,\h+.28);
\node[left] at (1.52,\h){\l};
}
\draw[white,thick] (1.63676,1.07)--(1.63676,1.63);
\draw[cutfig,thick] (2.52,.8)--(2.52,3.3);
\node[below,cutfig] at (2.52,.8){$1$};
\node[right,inkfig] at (2.06,2.8){$.536$};
\end{tikzpicture}
\caption{One offer at rank three. All loads increase by the same $x_e\simeq .186$. The price changes differ because $p$ is convex. The divider in the lower bar separates the first two vertex prices. The sum reaches one before a vertex fills.}\label{loadfig}
\end{figure}

While increasing a request, the derivative of the total vertex price with respect to accepted mass is
\[
             C\left(a|e|+d\sum_{i\in e}p(\ell_i)\right)\le C.
\]
At every prefix the prices cover every earlier edge because loads only increase. Summing them bounds the fractional optimum from above by weak duality. The total is at most \(C X_j\). This proves the algorithmic assertion. The arithmetic operation count of (4) assumes exact reals. Section 9 gives a finite alternative.

\smallheading{Why this shift is natural.}
The derivative charge splits into a fixed amount for each named resource and a term proportional to the current price of the request. The two endpoint normalizations force
\[
            1=\int_0^1\frac{ds}{C(a+ds)} .
\]
Thus minimizing the derivative bound in this family leads exactly to (1). Optimality among all algorithms requires the price-integral converse below.

\secx{3}{Submodular capacities, maximal inequalities and future rewards}{packing}
On a finite ground set \(V\) let \(f\) be nondecreasing, nonnegative and submodular with \(f(\varnothing)=0\). A vector \(\ell\ge0\) of used amounts must belong to
\[
           P(f)=\{\ell:\ell(S)\le f(S)\text{ for all }S\subseteq V\}.
\]
Each arrival specifies a nonnegative vector \(u\), with each positive entry at least one and \(0<\sum_i u_i\le r\). Accepting \(s\) units adds \(su\) to \(\ell\) and earns \(s\). The resource law is known. This includes simultaneous budgets on intersecting groups with submodular ranks and, by a direct sum of rank functions, the intersection of \(r\) matroid constraints on the same allocation vector.

\place{C}\startresult{Theorem C}
In this model the exact worst-case competitive fraction is again \(c_r\). This includes real-valued rank functions. A price calculation using the nested maximizers of \(S\mapsto\ell(S)-t f(S)\) suffices at each update.
\end{statement}
\place{Cp}\begin{proof}
For \(t\in[0,1]\) let \(A_t\) be the largest maximizer, and \(M(t)\) the maximum, of that expression. The union of maximizers is a maximizer by supermodularity. The sets decrease with \(t\) and increase under coordinatewise increases of \(\ell\). Indeed compare the two optimal sets to their union for the problem with larger loads and smaller multiplier, and to their intersection for the other. The gain in the sum is nonnegative by submodularity and monotonicity, so the larger maximizer contains the union. Put
\[
            w_i=\sup\{t:i\in A_t\}.
\]
All elements belong to \(A_0\). Each \(w_i\) is a continuous piecewise affine function of the loads. To see this, membership is equivalent to the following property for every \(T\) omitting \(i\). Some \(S\supset T\) containing \(i\) has \(\ell(S)-\ell(T)\ge t(f(S)-f(T))\). Necessity uses \(S=T\cup A_t\) and supermodularity, and sufficiency uses a maximizing \(T\) if \(A_t\) omits \(i\). The resulting minimum over \(T\) of maximum ratios, capped at one, proves the claim. A zero-denominator choice allows the full interval. At feasible loads \(w_i=1\) precisely when \(i\) belongs to a tight set.

The support value of the resource prices \(p(w_i)\) is
\[
 D(\ell)=\max_{z\in P(f)}\sum_i z_i p(w_i)
      =\int_0^1 f(A_t)p'(t)\,dt
      =p'(0)\ell(V)+\int_0^1 M(t)p''(t)\,dt.                      \tag{5}
\]
For the middle equality sort the prices decreasingly. The increments of \(f\) on this order form a feasible vector by diminishing returns and realize every prefix bound. For the last equality use \(M'=-f(A_t)\) almost everywhere, \(M(0)=\ell(V)\) and \(M(1)=0\). In particular \(D(0)=0\), even in the presence of loops. Along \(\ell+s u\), differentiating (5) gives the right derivative
\[
                    \frac{d^+D}{ds}=\sum_i u_i p'(w_i).
\]
Indeed the largest maximizing set gives the largest directional derivative for \(u\ge0\). The maximum is finite piecewise linear and the derivatives are bounded by \(\sum_i u_i\).

Increase \(s\) until the price \(\sum_i u_i p(w_i)\) reaches one. On the first tight constraint involving a positive entry, the price is at least one, so feasibility is preserved. Before stopping, the derivative of \(D\) is at most \(C_r\) by (3). For \(r=1\) use \(p(x)=x\). All the earlier requests remain covered, so \(D\) bounds the prefix optimum, proving the result. The sharp example already has separate unit capacities.
\end{proof}

For a capacity oracle (5) is an exact mathematical specification. It does not give the two short scans of (4) for general \(f\). At any one load, \(A_t\) and the prices can be bracketed by submodular minimization at scalar trial levels. The number and cost of oracle calls must be included in using the theorem.

\smallheading{A maximal inequality.}
There is a probabilistic form of the online constant. The time used to recognize one event can be different from the time used to recognize any other. The final selection can be made with knowledge of the whole path.

\place{maximal}\startresult{Theorem D}
Let \(Y_i(t)\), \(i\in V\), be nonnegative supermartingales on the same filtration, \(t=0,1,\ldots\), with \(V\) finite. Form the random hypergraph of sets \(e\) of size at most \(r\) for which
\(\sum_{i\in e}Y_i(t)\ge1\)
at some time. If \(M\) is its largest fractional matching, then
\[
                      \E M\ \le\ C_r\sum_i\E Y_i(0) .              \tag{M1}
\]
The constant is sharp even for integral matching, bounded martingales on finite trees, and sets restricted to one vertex from each of \(r\) parts. For \(r=1\) use \(C_1=1\).

More generally let \(Y_S(t)\) be nonnegative supermartingales indexed by subsets of \(V\). For a prescribed finite collection of requests as in Theorem C, retain every \(u\) for which
\(\sum_S u(S)Y_S(t)\ge1\)
at some time, where \(u(S)=\sum_{i\in S}u_i\). For the largest total feasible allocation \(M_f\) to the retained requests under \(P(f)\),
\[
                      \E M_f\ \le\ C_r\sum_S f(S)\E Y_S(0).         \tag{M2}
\]
\end{statement}

\place{maxproof}\begin{proof}
Process each request at its first qualifying time, breaking ties by a fixed order. Start with residual budgets \(f(S)\). For every allocation the decrease of their scalar product with the current prices is at least the allocated amount. Between times the conditional expectation of this scalar product cannot increase, since all residuals are nonnegative and known at the earlier time. Thus the expected allocation is at most its initial value. Theorem C compares the final allocation pathwise with \(M_f\). Pass to increasing finite horizons. This proves (M2) and gives (M1) by taking singleton prices and unit capacities.

For a second proof of (M1), let \(Y_i^*=\sup_t Y_i(t)\) and use \(0<a<1/r,\ b=1-(r-1)a\). The clipped values \(\min(1,(Y_i^*-a)_+/(b-a))\) cover all retained edges. This even permits separate times for the vertices within an edge. The scalar weak maximal inequality gives
\[
 \E \min(1,(Y_i^*-a)_+/(b-a))
         \le\frac{\E Y_i(0)}{b-a}\int_a^b\frac{ds}{s}.
\]
Minimize in \(a\). The same sharpness constant can be forced even with a common hitting time for all members of each selected edge.

Use the finite price list from the converse of Theorem A in \S4 with positive edge values \(t_1>\cdots>t_m>0\), and put \(t_{m+1}=0\). Choose a stopping index \(J\) with probability \((t_j-t_{j+1})/t_1\) at \(j\). At step \(j\), before revealing whether \(J=j\), display price \(y_i/t_j\) if \(J\ge j\) and zero otherwise. These prices are martingales through step \(m\), since the conditional survival probability is \(t_{j+1}/t_j\). Start at step one. On \(J=j\) the ever-qualified edges include every edge of value at least \(t_j\). Therefore the expected integral matching size divided by the initial price sum is at least
\[
         \frac{\sum_j (t_j-t_{j+1}) I_{\ge t_j}}{\sum_i y_i},
\]
where \(I_{\ge t_j}\) uses those edges. This is the integral ratio made arbitrarily close to \(C_r\) in the converse of Theorem A. For a singleton take the constant martingale one.
\end{proof}

\smallheading{An exact test for decisions with future rewards.}
The conditional prices are more than one way of certifying a bad sequence. On a finite tree they give a necessary and sufficient test for simultaneous performance, with arbitrary information at the leaves.

At node \(a\) choose a nonnegative amount \(x_a\) of request \(u_a\), using only the history at that node. Require feasibility under \(P(f)\) along every root-to-leaf path. Assume the requests are nonzero. Let \(K_l\) be the compact polytope of feasible amount vectors on path \(l\). The terminal reward \(\Phi_l:K_l\to\R\) is continuous and concave. It may depend on the entire history, and the function itself may be revealed only at the leaf. The model specifies the tree of possible continuations before play. For real path prices \(b_l=(b_{la})_{a\in l}\) write
\[
       h_l(b_l)=\max_{y\in K_l}
          \left(\Phi_l(y)-\sum_{a\in l}b_{la}y_a\right).
\]
For example a nonlinear statistic of a record selected by the allocation can be paid in expectation. The resulting reward is linear in the masses, with no concavity condition on the statistic in the records.

\place{tree}\startresult{Theorem E}
An adapted allocation pays at least \(g_l\) at every leaf if and only if the following inequality holds for every full-support probability law on the leaves, every choice of \(b_l\), and all nonnegative martingales \(Z_S\) satisfying the conditional cover on the second line at every node.
\[
 \begin{aligned}
     \E g_l &\le \E h_l(b_l)+\sum_S f(S)\E Z_S(0),\\
     \sum_S u_a(S)Z_S(a)&\ge \E[b_{la}\mid a].
 \end{aligned}                                                     \tag{M3}
\]
For a linear reward \(\sum_{a\in l} b_{la}x_a\) use just these coefficients and omit \(h_l\). In this linear case the test is an ordinary finite linear program after multiplying the conditional inequalities by node probabilities.
\end{statement}

\place{treeproof}\begin{proof}
For fixed positive leaf probabilities \(\lambda_l\), the maximum expected linear payment uses coefficient \(\sum_{l\ni a}\lambda_l b_{la}\) at node \(a\). Dualize all path budgets, with multipliers \(\lambda_l z_{Sl}\ge0\) for the constraint on subset \(S\) at leaf \(l\). The dual inequalities at \(a\), divided by its probability, are exactly the conditional covers for \(Z_S(a)=\E[z_{Sl}\mid a]\). The minimum dual cost is the initial-price term in (M3).

For a concave reward, take a separate copy \(y_l\in K_l\) at each leaf and require \(y_{la}=x_a\). Dualize these equalities with free multipliers \(\lambda_l b_{la}\), retaining the original path constraints on \(x\). The infimum over multipliers equals the optimum. Indeed the product of the copy polytopes and the adapted feasible polytope is compact convex, the Lagrangian is continuous concave on this product and affine in the multipliers, and minimizing first enforces the equalities. Finite-dimensional minimax thus permits interchange. The leaf maxima give \(\E h_l\) and the adapted linear maximum was just computed.

Finally the downward closure of the attainable reward vectors is closed and convex by compactness and concavity. Separation tests its membership by every probability vector on the leaves. Full-support laws suffice by continuity of the maximum expected reward on a compact set. This proves the equivalence.
\end{proof}

In particular with known unit payments, (M2) is exactly the inequality needed for the universal fraction \(c_r\) in (M3). Indeed the conditional covers make every offered request qualify, and one can include the separate path optimum in the terminal target. For an arbitrary linear payment even the coefficients can vary between leaves through the same node. The test retains their conditional means. It charges the tree and the separate optimization over paths. No assertion that an implicitly specified tree has a short representation is required.

\smallheading{From witnesses to a probability law.}
\place{cor}\startresult{Corollary 1}
Let finite input alphabets have arbitrary prescribed marginal masses. A score is the maximum of local tables involving at most \(r\) inputs each. Process the table entries in decreasing score order. One pass of fractional allocation, followed by residual completion, constructs a joint distribution whose probability of every upper level is at least \(c_r\) times the separately best probability. The same distribution gives this fraction for every later nonnegative increasing transformation.
\end{statement}
\place{corp}\begin{proof}
Treat each coordinate atom as a resource with its given mass. A table entry requests one unit of each atom it names per unit of probability. Impose total assigned mass at most one, by stopping forever upon reaching one. A level's separate maximum equals the prefix packing optimum capped at one. Indeed a successful outcome can be assigned to a witnessing entry. Conversely, select each entry with its assigned mass and impose the atoms it specifies. On the remaining mass for each coordinate use its normalized residual marginal, independently if desired. The constraints guarantee nonnegativity and the correct total for each fill. Unassigned total mass names no atoms. Every assigned success survives arbitrary completion. Trivial entries requiring no inputs can be handled by a fixed floor on the score. Invoke Theorem C with modular capacities until total mass one, and integrate the threshold comparisons thereafter. At a tie take the end of the tied group.
\end{proof}

For an arbitrary table one can always name the complete word. Smaller descriptions give a bound in terms of their arity and permit processing them without forming the entire table. In particular the largest violation of any collection of pairwise fitting requirements has \(r=2\). This law is constructed using the witness list. The order of the list is needed but the separate optimal values are not.

\secx{4}{The price integral for a whole list}{orders}
For the next two sections, use \(N\) as a scale for which there are at most \(rN\) vertices and the maximum fractional matching has size at most \(N\). Add isolated vertices to have exactly \(rN\). In the uniform case the second condition follows from the first. For arbitrary nonempty edges on \(rN_0\) vertices take \(N=rN_0\), since each unit of allocation uses at least one unit of capacity. For fixed \(r\), \(\log N=\log N_0+O_r(1)\), leaving the coefficient in (2) unchanged. For nonnegative edge values \(v_e\) decreasing along the list, let \(H(t)\) be the largest fractional matching in \(\{e:v_e>t\}\), and \(V(v)=\max_x\sum_e v_e x_e\). Put \(H(t)=0\) on an empty prefix. The largest common fraction of all fractional prefix optima is
\[
              \inf_{v}\frac{V(v)}{\int_0^\infty H(t)\,dt},           \tag{6}
\]
where the denominator must be positive. For comparison to integral optima use their sizes in the denominator alone. To prove (6), separate the feasible prefix vectors from the upper orthant beginning at the prescribed fraction of the separate optima. The separating coefficients are nonnegative. Their suffix sums are the \(v_e\)'s, and conversely every decreasing nonnegative list arises this way.

The dual of \(V(v)\) assigns nonnegative prices \(y_i\) to the vertices, covering every \(v_e\) by \(y(e)=\sum_{i\in e}y_i\), at total price \(V(v)\). Write \(q(s)\), \(0<s<1\), for the decreasing quantile of a uniform vertex price. Define
\[
 M(p)=\sup\{t\ge0:H(t)>Np\},\qquad 0<p<1
\]
using zero for the empty supremum. Then
\[
 V(v)=rN\int_0^1 q(s)\,ds,\qquad
              \int H=N\int_0^1 M(p)\,dp .                          \tag{7}
\]
For each \(0<a<1/r\) we have the moving-window inequality
\[
           M(p)/r\ \le\ J_aq(p):=\frac1{b-a}\int_a^b q(ps)\,ds,
                        \qquad b=1-(r-1)a.                           \tag{8}
\]
Indeed choose mass \(Np\) of a matching above the given threshold. Pad each selected edge to length \(r\) with zeros and randomly permute its entries. The law of a random entry is stochastically bounded by the upper \(p\)-fraction of the vertex prices, since a vertex supplies at most one unit. More explicitly, the number of incidences above any positive price is at most the number of vertices above that price. Delete a top fraction \(a\) in each of the \(r\) positions, splitting ties by auxiliary uniforms. At least \(1-ra\) mass remains in probability units. On a subset of precisely that mass the integral in each position is at most \(\int_a^b q(ps)\,ds\). Sum the bounds and use the lower bound on the sum of prices of each selected edge.

We will need the converse in a continuous model. For \(r\) uniforms \(U_i\) on \((0,1)\) with arbitrary dependence, take the score \(\sum_i q(U_i)\). Let \(M_q(p)\) be the supremum of thresholds exceeded with probability strictly greater than \(p\) in some coupling. If this scalar marginal has finite mean and decreasing density on its support above each interior quantile, then for almost every \(p\),
\[
                      M_q(p)/r=\inf_a J_aq(p).                       \tag{9}
\]
This is the reduced convolution bound with equality in~\cite[Proposition 2]{BLLW}. Put \(t=1-p\) and the trimming parameter \(ap\) in their formula (15). Suprema of lower and upper inverses agree except possibly at the discontinuities of the monotone extremal quantile. The version for arbitrary marginals in the upper direction also follows by the deletion argument in (8).

Integrating (8) with a fixed \(a\) gives
\[
   \int_0^1 J_a q(p)\,dp
      =\frac1{b-a}\int_a^b\frac1s\int_0^s q(u)\,du\,ds
      \le C(a)\int_0^1 q(u)\,du.                                   \tag{10}
\]
The matching construction in \S2 realizes the limiting constant of this calculation online. To see why it cannot be improved, first take \(q(p)=p^{-\alpha}\) for \(0<\alpha<1\). Its law has a decreasing density. From (9) the ratio of \(\int_0^1 M_q(p)\,dp\) to \(r\int_0^1q(p)\,dp\) is
\[
                  \inf_a \frac1{b-a}\int_a^b s^{-\alpha}\,ds
                          \ \longrightarrow\ C_r
                           \quad(\alpha\uparrow1).                 \tag{11}
\]
Use compactness in \(0\le a\le1/r\) with the value at the right endpoint defined by continuity. The functions for \(\alpha<1\) increase pointwise to \(C(a)\) with left endpoint infinity. For a convergent subsequence of minimizers compare first at any fixed smaller exponent, then let it tend to one.

\place{Ac}\begin{proof}[Converse for Theorem A]
Fix any proposed fraction strictly larger than \(c_r\). Cap the Pareto prices and round down on nested finite grids, increasing the cap as the mesh decreases. One can preserve a strict violation of the corresponding integral bound (11), since means and suprema of strict upper probabilities converge monotonically. For each positive distinct sum level choose a coupling attaining the best probability of reaching that level. For a finite scalar law all these couplings have finite supports. Approximate by rational laws with \emph{common} one-dimensional marginals. Indeed the equations equating all those marginals and all their masses are rational, so rational points are dense in the finite feasible polytope. Preserve the strict violation.

Use a denominator \(N\) common to all the coupling masses. Each of \(r\) parts has \(N\) vertices with the common price frequencies. Offer the complete \(r\)-partite hypergraph in decreasing order of edge price sums. Each threshold coupling supplies an integral matching above its level. Make \(N\) rows of its atoms, assigning distinct copies of a price in each part to its occurrences in these rows. Discard rows below threshold. Thus the integral denominator in (6) is at least \(N\) times the corresponding probability integral. Every fractional allocation earns at most the sum of vertex prices. The violation of (6) follows. This argument uses only the specific ordered list, without choices depending on the online behavior.

For a randomized online algorithm, run on that list and take the expected assignments. Every prefix agrees in expectation with running on the shorter input. Some fixed prefix must violate the proposed ratio. The algorithm may know the vertex set but cannot know the stopping point. If an additive constant is allowed in the definition of competitiveness, the strict separating inequality can be multiplied by taking arbitrarily many disjoint copies merged in the same order of prices.
\end{proof}

\secx{5}{The sharp finite-size upper bound on the loss}{limit}
Assume \(r>2\) for the next two sections. Write \(C=C_r\) and put
\[
 l(a)=-\log b,\qquad u(a)=-\log a,\qquad
 g(a)=\frac1{1-ra},\qquad D(a)=g(a)\int_{l(a)}^{u(a)}y\,dy .
\]
All unmarked derivatives of \(C(a)\) and \(D(a)\) below are at \(a_*\). Since \(D(a)=C(a)(l(a)+u(a))/2\),
\[
 D'<0,\quad C''>0,\qquad
 \frac{D'^2}{2C''C^2}=\frac{(1-ra_*)(1-2(r-1)a_*)}{8}=K_r.        \tag{12}
\]
Indeed, \(D'=\tfrac C2((r-1)/b_*-1/a_*)\) and
\(C''=(a_*^{-2}-(r-1)^2/b_*^2)/(1-ra_*)\), by stationarity.

We use a logarithmic change of variable,
\[
  v(x)=e^{-x}q(e^{-x}),\qquad
  T_a v(x)=g(a)\int_{l(a)}^{u(a)}v(x+y)\,dy=e^{-x}J_a q(e^{-x}).
\]
In particular \(\int_0^\infty v=\int_0^1q\). We shall prove matching estimates for the integral of the lower envelope of the \(T_a\)'s. An interval of length \(L\) on this scale corresponds to a ratio \(e^L\) of probabilities.

\smallheading{A bound for arbitrary nonnegative inputs.}
\place{Bp}
Given \(0<\omega<\pi\), as \(L\) tends to infinity one has, uniformly in nonnegative integrable \(v\),
\[
 \int_0^L\inf_a T_a v(x)\,dx\le
 \left(C-\frac{4\omega^2 C^2 K_r}{L^2}+O_{r,\omega}(L^{-3})\right)\int_0^\infty v.
                                                                       \tag{13}
\]
Take
\[
 \phi(t)=\frac{2D'}{C''}\,\omega\tan(\omega(t-1/2)),\qquad
 a(x)=a_*+L^{-1}\phi(x/L).
\]
The function and its derivatives are bounded on a fixed neighborhood of \([0,1]\). Its defining identity is
\[
                  \tfrac12 C''\phi^2-D'\phi'=-2D'^2\omega^2/C''.    \tag{14}
\]
Use this \(a(x)\) throughout the integral in (13). Choose \(R>u(a_*)+1\). A point \(v(z)\) can contribute only for \(0\le z\le L+R\). Its coefficient is bounded above by
\[
       \int_{\{0\le y\le R:\ l(a(z-y))\le y\le u(a(z-y))\}}
                                    g(a(z-y))\,dy .                 \tag{15}
\]
We enlarged the integral by omitting \(0\le z-y\le L\). For large \(L\) the two endpoint equations have unique roots in \([0,R]\) because the right sides have derivative \(O(L^{-2})\). With \(t=z/L\), one has
\[
                  a(z-y)=a_*+\phi(t)/L-y\phi'(t)/L^2+O(L^{-3}).
\]
A constant change of parameter contributes \(C+\tfrac12 C''\phi(t)^2/L^2+O(L^{-3})\) to (15). The coefficient of a further change \(\epsilon y\) is
\[
       g'\int_l^u y\,dy + g(u u'-l l')=D',
\]
by implicit differentiation of the endpoints. All derivatives here are bounded on the chosen neighborhood. Thus (15) is
\(C+(\tfrac12 C''\phi(t)^2-D'\phi'(t))/L^2+O(L^{-3})\).
Equations (12) and (14) give (13).

\begin{proof}[Lower bound on the common fraction in Theorem B]
Put \(L=\log N\), \(L'=L+4\log L\). Every positive value of \(H(t)/N\) is at least \(1/N\), since a single edge can be taken. Therefore cutting the integral of \(M\) at \(p=e^{-L'}\) costs at most the fraction \(L^{-4}\) of its total. Indeed \(\sup M\) is the largest edge value, paid on at least \(1/N\) of the probability interval. By (7)--(8) and (13) with \(L'\), for every decreasing list of edge values,
\[
        \int H\ \le\
        \left(C-\frac{4\omega^2 C^2K_r+o(1)}{\log^2 N}\right)V(v).
\]
Use (6), take the lower limit after subtracting \(c_r\) and multiplying by \(\log^2 N\), and let \(\omega\uparrow\pi\). This proves the desired lower bound for the fractional benchmark and hence also for the integral one.
\end{proof}

\secx{6}{Forcing the coefficient with integral matchings}{hard}
\place{Bc}
The upper bound on the common fraction needs both a nearly extremal scalar law and a discretization with a controlled number of vertices. Rational approximation with an unspecified denominator, as used for Theorem A, does not give this.

\smallheading{A nearly extremal scalar law.}
Put \(h=2+L^{1/8}\), \(\gamma=\pi/(L+2h)\), and define
\[
 v_L(x)=
 \begin{cases}
  \sin^2(\gamma(x+h)),&0\le x\le L,\\
  v_L(L)\exp(-(x-L)/h),& x>L.
 \end{cases}
 \qquad q_L(p)=v_L(-\log p)/p .                                     \tag{16}
\]
The sine tapers near both ends. The short exponential continuation keeps the inverse quantile admissible. The area beyond \(L\) is \(O(h^3/L^2)=o(L^{-1})\).

For large \(L\), \(q_L\) is strictly decreasing and convex. On \([0,L]\), the absolute values of \(v_L'/v_L\) and \(v_L''/v_L\) are \(O(h^{-1})\) and \(O(h^{-2})\), respectively. Thus \(e^x v_L(x)\) is increasing and convex. At \(L\) its logarithmic derivative goes from \(1-2\gamma\cot(\gamma h)\) to \(1-1/h\), an increase for large \(L\). Composition with \(-\log p\) proves the claim. The scalar distribution defined by this quantile has a decreasing density above its lower endpoint, by inversion on the two smooth pieces and the direction of the derivative jump. It therefore admits (9).

We claim
\[
 \frac{\int_0^L\inf_a T_a v_L(x)\,dx}{\int_0^\infty v_L}
          \ \ge\ C-\frac{4\pi^2 C^2K_r+o(1)}{L^2}.                \tag{17}
\]
Here are details of the second variation. For \(0\le x\le L-R\), with \(R\) a sufficiently large fixed constant, write \(s=(h+\min(x,L-x))^{-1}\). The minimum is confined to a fixed small compact neighborhood of \(a_*\). In fact \(v_L(x+y)/v_L(x)\to1\) uniformly for \(0\le y\le R\), by the log derivative bound including the continuation. The kernel masses truncated at \(R\) approach \(C(a)\) increasingly as \(R\to\infty\). Outside the neighborhood, choose \(R\) so that all truncated masses exceed \(C\) by a fixed amount, using compactness as in (11). At \(a_*\) the normalized value tends uniformly to \(C\). This proves localization, with \(R\) also large enough to contain all windows in the neighborhood.

On these windows
\[
 \frac{v_L(x+y)}{v_L(x)}
     =1+y\frac{v_L'(x)}{v_L(x)}+O(s^2)
\]
with the same order for the first two derivatives of the remainder in \(y\), by differentiating the sine squared. Hence \(T_a v_L(x)/v_L(x)\) equals \(C(a)+D(a)v_L'(x)/v_L(x)+O(s^2)\) in the \(C^2\) norm in \(a\), with uniformly bounded third derivative. The minimizer is \(a_*-D'v_L'(x)/(C''v_L(x))+O(s^2)\). Substitution gives
\[
 \inf_a T_a v_L(x)=T_{a_*}v_L(x)
      -\frac{D'^2}{2 C''}\frac{v_L'(x)^2}{v_L(x)}
      + O(v_L(x)s^3).                                               \tag{18}
\]
The integrated error is \(O(L^{-2}\log L)\) since \(v_L(x)\le H_r L^{-2}s^{-2}\) for a constant \(H_r\). Translating by the bounded window at \(a_*\) costs \(O(h^2/L^2)\) at the ends of \([0,L-R]\). Including the omitted continuation costs another \(O(h^3/L^2)\). Both are \(o(1/L)\). The remaining integral over \([L-R,L]\) is nonnegative. Finally
\[
 \int_0^\infty v_L(x)\,dx\sim L/2,\qquad
 \int_0^L\frac{v_L'(x)^2}{v_L(x)}\,dx
       =4\gamma^2\int_0^L\cos^2(\gamma(x+h))\,dx
       \sim 2\pi^2/L .
\]
This proves (17) by (12). The tangent function in (14) and the squared sine in (16) are dual choices. The factor \(4\) comes from differentiating the square of the taper.

\smallheading{A fixed number of vertices.}
For any nonnegative decreasing quantile \(q\) on \((0,1]\), assign vertex \(j\) of each part price \(q(j/N)\). Give every tuple the sum of its prices. Write \(I(t)\) for the integral matching size using edges of value strictly above \(t\). If \(0<p<\Prb(\sum q(U_i)>t)\) for some coupling of uniforms, then
\[
        I(t)\ \ge\ \lfloor Np\rfloor
              -r\left\lceil\sqrt{\lfloor Np\rfloor\log(2rN)}\right\rceil .          \tag{19}
\]
To see this, select a subevent of mass \(p\) on which the sum exceeds \(t\) and sample \(k=\lfloor Np\rfloor\) independent tuples conditionally. The case \(k=0\) is immediate. For each of the \(rN\) pairs of a part and a threshold \(j/N\), the expected number of sampled entries below \(j/N\) is at most \(k j/(Np)\le j\). Let \(D_0=\lceil\sqrt{k\log(2rN)}\rceil\). The one-sided Hoeffding inequality~\cite{Hoe} bounds the probability of a count at least \(j+D_0\) by \(e^{-2D_0^2/k}\). A union bound gives a realization with all strict counts at most \(j+D_0-1\).

Delete the \(D_0\) smallest entries' tuples in each part, taking the union of the deletions and deleting all tuples if necessary. The \(j\)-th remaining entry in each part in increasing order is at least \(j/N\). Assign that occurrence to vertex \(j\). The new prices dominate the sampled ones, and no vertex repeats. This proves (19).

\begin{proof}[Completion of Theorem B]
Set \(L=\log N-8\log\log N\) and \(p_0=e^{-L}\). Use \(q_L\) from (16), and let \(H_q(t)\) be the best continuous probability of strictly exceeding \(t\). Where \(H_q(t)>p_0\), let \(p\) increase to this probability in (19). Then
\[
             I(t)/N\ \ge\ (1-O_r((\log N)^{-7/2}))\, H_q(t).
\]
Integrating over these thresholds gives a lower bound of this same factor times \(\int_{p_0}^1 M_{q_L}(p)\,dp\), by layer cake, for \(\int I(t)\,dt/N\). By (9) the latter quantile integral equals \(r\int_0^L\inf_a T_a v_L(x)\,dx\). The sum of vertex prices is at most \(rN\int_0^1q_L\) by the right endpoint Riemann sums. Thus the integral of the integral matching sizes divided by the total vertex price is at least
\(C-4\pi^2 C^2K_r/L^2+o(L^{-2})\).
Offer all tuples in decreasing order of their sums. Apply (6) with integral benchmarks and then take reciprocals. Since \(L/\log N\to1\), this is the required upper bound on the common fraction. Together with \S5 it proves (2).
\end{proof}

\secx{7}{How much is the list worth in advance?}{information}
The obstruction in \S6 works against a planner who sees everything. We next take information away from the planner. This changes the size of the correction by more than any fixed power of \(\log N\). We can even promise a perfect matching.

\place{onlineproof}\smallheading{Charging one day.}
Suppose nonnegative prices are displayed at the beginning of a day. Within the day present only edges of price sum at least one. After allocation change the prices at random so that each vertex's conditional expected next price is at most its current price. Then the expected total online allocation through all the days is at most the initial sum of prices. Indeed the sum of prices times unused capacities decreases by at least the allocation during each day and cannot increase in conditional expectation between days. The prices may be revealed to the player. We shall arrange for one of the edges presented during each day to be removed immediately afterwards, together with all its vertices. The removed edges then constitute an integral matching. All the removal decisions are independent of the player's choices.

\smallheading{The stationary construction.}
Write
\[
       d=a_* b_*=\frac1{rC},\qquad \gamma=1-d .
\]
The equality follows by stationarity in (1). Suppose there are \(k\) active slots in each part, ordered in decreasing price \(q_1,\ldots,q_k\). Remove a random slot \(J\) with distribution function \(F_j\). A surviving vertex in slot \(j\) moves up one slot if \(J<j\), otherwise it stays. Put a new vertex in the last slot. The conditional price condition on the old vertices holds if
\[
            (1-F_j)q_j+F_{j-1}q_{j-1}\le q_j .
\]
Here and below the term with index zero means zero. Thus \(F_j q_j=d\) works whenever \(q_k=d\). This identity explains the Pareto quantile \(d/u\) in the matching problem. The \(r\) removal ranks must now be coupled so that their price sum is at least one. A coupling for the continuous Pareto quantile exists by (9) in the limit. A fixed finite list of slots incurs both a rank discretization error and a cost for the initial vertices.

We improve the balance by varying the number of slots. An increase in the number requires a change in the law of removal. The choice of the entering price will cancel the first variation in the convolution bound, and its own first variation will sum to a boundary term.

\smallheading{A perturbation of the removal law.}
Define
\[
    h(x)=\gamma(1-x^2)/2,\qquad
    \psi(u)=h\left(\frac{1-d/u}{\gamma}\right)
             \quad(d/2\le u\le1),\qquad
    A=\frac{\int_{a_*}^{b_*}\psi(u)\,du/u}
            {\log(b_*/a_*)}.                                       \tag{20}
\]
Extend \(\psi\) to a bounded \(C^2\) function on \([0,1]\), for example by its quadratic Taylor polynomial on the remaining interval. For small real \(\delta\) put
\[
                   Q_\delta(u)=\frac{d+\delta(A-\psi(u))}{u}.
\]
There is a coupling of uniform ranks \(U_i\), \(1\le i\le r\), with
\[
                    \sum_i Q_\delta(U_i)\ge1-C_0\delta^2
                       \quad\text{almost surely},                  \tag{21}
\]
where \(C_0\) depends only on \(r\) and the fixed extension.

To prove this, first multiply \(Q_\delta(u)\) by \(u^\eta\), \(0<\eta<1/4\). These quantiles are integrable, strictly decreasing and convex for small \(|\delta|\), uniformly in \(\eta\), by differentiating and using bounded first and second derivatives of the perturbation. Thus the associated densities decrease. Let \(p\uparrow1\) in (9). The resulting essential lower bound is at least the infimum over \(a\) of \(rJ_a(u^\eta Q_\delta)(1)\). Indeed at \(p<1\) the averages are at least those at one. Take couplings succeeding with probabilities tending to one at thresholds approaching this infimum. A weak limit of their rank laws has uniform marginals and satisfies the bound almost surely, by continuity in the interior and zero boundary mass. Let \(\eta\downarrow0\). The infima converge to the unattenuated infimum by the compactness argument in (11). The limiting lower bound follows by the same weak limit argument, since \(Q_\delta\ge u^\eta Q_\delta\).

At \(\delta=0\) the last objective is \(rd C(a)\), with unique minimum one at \(a_*\) and positive second derivative there. The coefficient of \(\delta\) vanishes at \(a_*\) by (20). The objective is bounded below by \((1-O(|\delta|))rd C(a)\) everywhere. Thus the minimum stays in a fixed interior neighborhood, where the perturbation is Lipschitz in \(a\). Minimizing a positive quadratic lower bound minus \(O(|\delta||a-a_*|)\) proves (21).

\smallheading{Choosing the number of slots.}
Use \(T\) days. For \(0\le t\le T\) define
\[
       K(t)=(m_0+t(T-t)/T)^{2/3},\qquad
       \delta_t=K'(t),\qquad B_t=1+\lfloor K(t)\rfloor .
\]
We take \(m_0\) to be a sufficiently large constant depending only on \(r\) and consider \(T\ge m_0\). Uniformly with \(K=K(t)\) we have
\[
 |\delta_t|\le K^{-1/2},\qquad K''(t)=O(K^{-2}),\qquad
 \sum_{t=0}^{T-1}K(t)^{-1}=O(T^{1/3}),\qquad
 \sum_{t=0}^{T-1}\delta_t=O(1).                                     \tag{22}
\]
For the last sum compare with the integral, which vanishes, and use the bounded variation of \(K'\). Each step changes \(B_t\) by at most one. In every part there are \(B_t\) active slots on day \(t\), numbered from one. Their prices are
\[
  q_j(t)=\left(1+\frac{D}{K(t)}\right)
      \left(1-(\gamma-A\delta_t)\frac{j-1}{K(t)}\right),
       \quad 1\le j\le B_t .                                      \tag{23}
\]
The constant \(D>0\) will be fixed first, then \(m_0\) taken large enough. In particular the last price before scaling is \(d+A\delta_t+O(K^{-1})\).

Each day remove one vertex in each part and close up the ranks. Introduce \(B_{t+1}-B_t+1\) new vertices at the end, a number between zero and two. The vertices waiting to enter have their exact entry prices from the beginning. The retired vertices have price zero. For a single part, set \(B=B_t,\ q_j=q_j(t),\ q_j^+=q_j(t+1)\), extending the affine formula one slot if necessary. Choose the distribution function of the departing rank by
\[
            F_j q_j^+=q_B^+-\sum_{k=j+1}^{B}(q_k^+-q_k),
                   \qquad 1\le j\le B .                            \tag{24}
\]
It satisfies \(F_B=1\) and
\[
            (1-F_j)q_j^+ + F_{j-1}q_{j-1}^+=q_j\quad(j>1).
\]
For \(j=1\) the left side is smaller than \(q_1\) for large \(m_0\), since \(F_1\to d>0\) as \(K\to\infty\). In particular the extension at \(B>B_{t+1}\) multiplies zero in the conditional expectation.

\smallheading{Verification of the law and the coverage.}
Here the uniformity of errors matters because \(D\) will absorb a rounding loss. Write \(x_j=(j-1)/K,\ \delta=\delta_t\), and \(q_j^0=1-(\gamma-A\delta)x_j\). By (22),
\[
 q_j^+-q_j=\frac{\gamma\delta x_j}{K}+O(K^{-2})+O_D(K^{-5/2}).
\]
The last term includes the change in the factor \(1+D/K\). Divide (24) by the common next-day factor and sum the affine progression. Since \(x_B=1+O(1/K)\),
\[
                 F_j q_j^0=d+\delta(A-h(x_j))
                          +O(K^{-1})+O_D(K^{-3/2}).                \tag{25}
\]
The unmarked constants are independent of \(D\). More explicitly, the leading sum is
\(\gamma\delta\sum_{k>j}x_k/K=\delta h(x_j)+O(|\delta|/K)\).
The distribution is positive by (25). Consecutive numerators in (24) change by \(O_D(K^{-3/2})\), whereas the denominators decrease by \((\gamma+o(1))/K\). Thus \(F_j\) increases strictly. Its steps after the first are \(O(1/K)\), with an absolute bound depending only on \(r\) once \(m_0\) is large enough for the fixed \(D\).

Use the uniform ranks from (21) and take the first \(j\) with \(F_j\ge U_i\) in part \(i\). If any rank is one, (23) already covers the edge. Otherwise for \(u=U_i\) in the interval selecting \(j\) we have \(u\ge d/2\). Equation (25) gives
\[
       x_j=\frac{1-d/u}{\gamma}+O(|\delta|+K^{-1}),\qquad
       q_j^0=Q_\delta(u)+O(K^{-1})+O_D(K^{-3/2}).                   \tag{26}
\]
Indeed replace \(F_j\) by \(u\), then use the first relation inside \(h\), whose error is multiplied by \(\delta\). The sum before scaling is at least \(1-C_1/K-O_D(K^{-3/2})\) by (21), for \(C_1\) independent of \(D\). Take \(D>C_1+1\) and increase \(m_0\) if necessary. The scaled prices cover every departure tuple of positive probability.

\smallheading{The fixed input distribution.}
At a given day the possible departure tuples have a joint distribution with the prescribed rank marginals, supported on edges of price sum at least one. One may use a distribution with at most \(rB_t\) atoms by taking a vertex of this finite system of marginal equations. Fix such a distribution and an ordering of its support in advance for each day. Offer the corresponding edges in that order. Only then reveal the sampled departure tuple and remove its vertices. The sequence of samples can be drawn before the game, independently of all decisions. Repeated offers are harmless. The length is deterministic and is \(O_r(T^{5/3})\). After the last day, match the \(B_T\) remaining vertices per part by \(B_T\) additional edges. Together with the departures this gives a perfect matching. The extra edges can add at most \(B_T=O_r(1)\) to the online payment.

There are \(T+B_T\) vertices per part. The initial active vertices cost \(O_r(1)\). Each entering vertex costs \(d+A\delta_t+O_D(K(t)^{-1})\), including the possible second-to-last slot. Summing in a single part gives
\[
 \begin{aligned}
 \sum_{t<T}(1+B_{t+1}-B_t)
              (d+A\delta_t+O_D(K(t)^{-1}))
       &=dT+O_r(T^{1/3}).
 \end{aligned}
\]
For clarity, \(B_T=B_0\) and
\(\sum_{t<T}(B_{t+1}-B_t)\delta_t=\sum_{t<T}\delta_t^2+O(1)\).
Replace \(B_t\) by \(K(t)\) using summation by parts against the bounded-variation sequence \(\delta_t\). The first difference of \(K\) differs from \(\delta_t\) by \(O(K^{-2})\). Now apply (22).

The conditional price bound gives expected online payment at most \(rdT+O_r(T^{1/3})\). Choose \(T=N-1-\lfloor m_0^{2/3}\rfloor\). Since \(rd=c_r\), the claimed upper bound follows by averaging over the input distribution, also for a randomized player. Some fixed input gives the bound with expectation over its private randomness alone.

\smallheading{A strict gain at finite size.}
For the other direction use the rule of \S2. Its first edge of size \(r\) obtains an increment \(x_0>0\) defined by \(rp(x_0)=1\). Its price charge is exactly one, strictly less than \(C x_0\) by the strict derivative inequality before the crossing for \(r>2\). This saving persists at every nonempty prefix. Since \(P_j\le N\) in the partite model, the competitive fraction is at least \(c_r+(x_0-c_r)/N\). This completes the proof of Theorem B$'$.

\secx{8}{Nonlinear rewards revealed after allocation}{uncertainty}
Suppose each edge is a set of \(k\) vertices, with \(2\le k\le r\). The value of the final allocation may be unknown until after all decisions are made. Fix a schedule \(0<v_k\le1\) of guaranteed payments. For every realized list and every feasible allocation \(x\) the terminal reward satisfies only
\[
              \sum_e v_{|e|}x_e\le\Phi(x)\le\sum_e x_e .           \tag{27}
\]
At different prefixes the functions may differ. They can depend jointly on all earlier decisions through the allocation vector. They need have no continuity, monotonicity or concavity. For a specified function compare to its supremum on feasible allocations at that prefix. The same convention applies to the integral comparator. Each occurrence of an edge has its own allocation coordinate.

Call the schedule convex if \(v_{k+1}-v_k\) is nondecreasing. Define
\[
   D(z)=\max_{2\le k\le r}\frac{z-1+k}{v_k},\qquad
   C(v)=\min_{z\ge1}\frac{\log z}{z-1}\,D(z),                       \tag{28}
\]
with the continuous convention at one. A linear schedule is allowed. For example a larger group can carry a stronger guaranteed return.

\place{mixed}\startresult{Theorem F}
For a convex schedule the optimal fraction against every future reward in (27) is \(1/C(v)\). A single online rule attains it simultaneously. The converse holds for a planner who sees the list before fixing one fractional allocation for every prefix and every later reward. It holds even for linear rewards and integral comparators. The lower guarantee holds for every schedule. For equality it suffices that at a minimizer the active sizes in (28) contain the two integers bracketing the real number
\[
                  \kappa(z)=\frac{(z-1)^2}{z\log z-z+1},
                  \qquad \kappa(1)=2.                             \tag{29}
\]
When this number is integral only that size need be active.
\end{statement}

\smallheading{Example.}
If \(v_k=(k+1)/(r+1)\), \(r\ge3\), take \(z=2\). All the terms of \(D(2)\) agree and \(2<\kappa(2)<3\). The sharp simultaneous fraction is \(1/((r+1)\log2)\). Even with two available sizes, picking the worse of the two separate competitive ratios would give a strictly larger answer.

\place{mixedproof}\begin{proof}
\emph{Online bound and active sizes.}
Use the price \((z^x-1)/(z-1)\) of a vertex of load \(x\), using \(x\) at \(z=1\), and increase an edge only until its sum of prices is at least one. While a size \(k\) edge is increasing, the derivative of total price is at most \((z-1+k)\log z/(z-1)\). At the minimizing parameter this is at most \(C(v)v_k\). Thus even the lower payment in (27) competes with the upper benchmark.

The minimum exists by growth at infinity. For \(z>1\) the sign of the derivative of the \(k\)th term in (28) is the sign of \(\kappa(z)-k\), by differentiation. The function \(\kappa\) increases from two to infinity since \((z+1)\log z>2(z-1)\) for \(z>1\). Each term decreases up to its minimum and increases thereafter. At an interior minimum the active sizes therefore straddle \(\kappa(z)\), and this condition also suffices. At one, size two must be active. For a convex schedule the active indices form an interval of integers, since the affine function \((z-1+k)/D(z)\) is below \(v_k\) and agrees with it at these indices. This proves the stated condition.

\smallskip\noindent\emph{Why the converse needs different sizes together.}
Replace each offered edge by \(L\) consecutive copies. A future linear reward can pay one on one copy and \(v_k\) on the others. Choose a copy of least expected allocation in each group, independently of the player's realized random choices. At group endpoints the best integral comparator still obtains the full cardinality, whereas the expected payment of the player is at most its expected lower payment plus \(1/L\) times its expected cardinality. The latter term is at most \(1/(L\min_k v_k)\) times its lower payment. Letting \(L\to\infty\) reduces the converse to comparing the weighted prefix payments \(\sum_{e\le j}v_{|e|}x_e\) with the unweighted integral matching sizes. In particular at an integral active \(\kappa(z)=k\) the converse follows at once from Theorem A at size \(k\).

Fix a nonintegral \(\kappa(z)\in(k,k+1)\) with both sizes active. Use the notation
\[
             a=1/D(z),\quad b=za,\qquad
             v_j=b+(j-1)a\quad(j=k,k+1).
\]
We have \(b>(k-1)a\) since \(z\) exceeds the minimizing parameter for size \(k\). We need to assemble a population of scalar prices into groups of the two sizes. Every group must cover its corresponding \(v_j\), and the total number of groups must approach the upper bound used by the algorithm.

\smallskip\noindent\emph{A division of the truncated Pareto distribution.}
The following fact is the crucial step. The probability density
\[
                  f_z(x)=\frac{z}{(1+(z-1)x)^2},
                  \qquad 0<x<1,                                  \tag{30}
\]
is a mixture of two decreasing densities, one of mean \(1/k\) and the other of mean \(1/(k+1)\). Its own mean is \(1/\kappa(z)\). Moreover, \(j\) copies of the corresponding component of mean \(1/j\) can be coupled to have sum one almost surely.

To prove the division, write the variable as a uniform draw in \([0,S]\), where \(S\) has density \(-s f_z'(s)\) on \((0,1)\) and mass \(1/z\) at one. This follows by integrating \(1/s\) against the mixing measure. Put
\[
       l=\frac2{k+1},\quad h=\frac2k,\quad
       m=\E S=\frac{2}{\kappa(z)},\quad
       \lambda=\frac{m-l}{h-l}.
\]
We seek a portion of the mixing measure of mass \(\lambda\) and mean \(h\). Its complement then has mean \(l\).

For \(k=2\), the atom at one is enough. Indeed \(\lambda=6/\kappa(z)-2\le1/z\). On clearing denominators the difference has the sign of
\[
              2z^3+3z^2-6z+1-6z^2\log z ,
\]
which vanishes at one and has derivative \(6(z^2-1-2z\log z)\ge0\).

For \(k\ge3\) we claim
\[
         \E(l-S)_+\ge(h-l)/4,\qquad \E(S-h)_+\ge(h-l)/4 .        \tag{31}
\]
Here are the estimates. The second follows from \((1-h)/z\) contributed by the atom at one, since \(z\le 2(k-2)(k+1)\). For this last inequality put \(x=2(k-2)(k+1)\). Then
\[
       2(k-2)+\frac{k-1}{k+1}-\frac{k}{(k+1)x}>\log x .
\]
It holds at three, and the left derivative in the real variable \(k\) is at least two while the right derivative is at most \(5/4\). This gives \(\kappa(x)>k+1\). For the first estimate in (31) the distribution function on the open interval is
\[
                  G(s)=\frac{z(z-1)s^2}{(1+(z-1)s)^2}.
\]
It is increasing in \(z\). If \(k\ge4\), then \(z\ge k\) by \(\log k\ge(k-1)(2k-1)/k^2\), valid at four and preserved by differentiation. Thus \(G(l/2)=z(z-1)/(z+k)^2\ge1/(2k)\), so integrating from \(l/2\) to \(l\) suffices. For \(k=3\), \(\kappa(8/3)<3\). At \(z=8/3\) the sum \(G(1/4)+G(3/8)\) exceeds \(1/3\). Integrate on the two intervals of length \(1/8\) starting at these points.

To use (31), let \(S_0\) take values \(h,l\) with probabilities \(\lambda,1-\lambda\). For \(s\in[l,m]\) its expected lower excess \(\E(s-S_0)_+\) is at most \(\lambda(1-\lambda)(h-l)\). For \(s\in[m,h]\) the same bound holds for its upper excess. By (31) and equality of means it follows that \(\E(S-s)_+\ge\E(S_0-s)_+\) for every \(s\), the outside intervals following directly from Jensen. The largest first moment carried by a portion of mass \(\lambda\) is \(\inf_s\{\lambda s+\E(S-s)_+\}\), by taking the top portion and splitting any boundary atom. This is at least \(\lambda h\), while a proportional portion has first moment \(\lambda m\). Interpolate the two portions. This proves the required division and hence the mixture assertion for (30).

Each resulting uniform mixture has decreasing density and support from zero up to some point at most one. For its upper quantile \(Q\), the right derivative at \(a'=0\) of
\[
          \frac{1}{1-ja'}\int_{a'}^{1-(j-1)a'}Q(s)\,ds
\]
is \(1-Q(0)-(j-1)Q(1)\ge0\), with endpoint values taken by limits. This average is convex in \(a'\), by writing the integral as an expectation at an affine argument. Its minimum is \(1/j\). Equation (9) at rank \(j\) and passage to probability one as in (21) give a coupling with sum at least one almost surely. The mean forces equality.

\smallskip\noindent\emph{Filling the groups.}
Take a continuum of vertices of mass one with price \(Y=\sigma/U\), \(U\) uniform on \((0,1)\), where
\[
                     \sigma=\frac{ab}{b+(k-1)a}.
\]
We construct a measure on groups of sizes \(k,k+1\). The expected counting measure of the vertices used is dominated by the available measure. The total group mass is
\[
                  \E\min(1,(Y-a)_+/(b-a))
                     =\sigma\,\frac{\log z}{b-a}=\sigma C(v).     \tag{32}
\]
Indeed, for \(a<Y<b\) the variable \((Y-a)/(b-a)\) has conditional density (30). Split the population in the proportions just proved. On each component of mass \(p_j\) use the sum-one coupling with group mass \(p_j/j\). These groups have price sum \(ja+(b-a)=v_j\), and all their vertex masses are used.

For every \(Y\ge b\) make a size \(k\) group by attaching \(k-1\) vertices of prices at most \(a\), each at least \((v_k-Y)_+/(k-1)\). To verify availability, the total low mass \(1-\sigma/a\) equals \((k-1)\sigma/b\). For \(\sigma\le s\le a\) the required mass above \(s\) is at most
\[
 (k-1)\sigma\left(\frac1b-\frac1{b+(k-1)(a-s)}\right)
                 \le\sigma\left(\frac1s-\frac1a\right).
\]
The last inequality follows by integration of \((k-1)^2/(b+(k-1)(a-u))^2\le1/u^2\) from \(s\) to \(a\), using \(b\ge(k-1)a\). Smaller \(s\) are covered by total mass. Sorted coupling therefore makes all attachments possible. The price sums reach \(v_k\). These groups use one unit of clipped price at the high vertex alone, and the interior groups each use exactly one unit. This proves (32).

\smallskip\noindent\emph{One finite list for all thresholds.}
Order the edges by \(\sum_{i\in e}y_i/v_{|e|}\). Integrated weighted prefix payment then cannot exceed the total price of the vertices, by the same calculation as (6). For every threshold \(t\ge1\), use the preceding construction on ranks \((0,1/t)\). They have \(t\) times the original prices and form qualifying groups of mass \(\sigma C(v)/t\).

Here is a finite realization. Remove ranks below \(1/n\), losing at most \(1/n\) groups in mass at any one threshold. On \([1/n,1]\) round prices up on a finite interval partition of the ranks with rational endpoints so that the total cost is at most \(\sigma\log n+1\). For each distinct edge level the masses on the resulting group types obey the vertex capacities. There are finitely many types and levels. The best such mass at each level is the optimum of a rational packing program with integer incidence counts, hence has a rational optimizer. Use a common denominator to clone the vertices. Every group list becomes an integral matching by assigning a different copy to every occurrence of the same price, including occurrences within one group. Offer all subsets of the permitted sizes in decreasing order of their level. Endpoints of the level intervals have zero measure. The integral of the separate matching sizes, in the same normalization as the cost, is at least
\[
       \int_1^n\left(\frac{\sigma C(v)}t-\frac1n\right)dt
                       \ge\sigma C(v)\log n-1 .
\]
Dividing by the price bound and letting \(n\) tend to infinity proves the converse. The preliminary duplication argument now gives the claim for every later reward. For randomization the hard linear reward can be fixed against the expected allocations.
\end{proof}

\secx{9}{A one-pass certificate with a finite price table}{fractional}
A finite approximation to (4) can operate on integer counters. This construction concerns separate unit capacities. Let \(r\ge3\), choose a depth \(L\ge1\) and a rational \(v>1\), and put \(z=v^L\). Use the table
\[
       P_j=(v^j-1)/(z-1)\quad(0\le j\le L),\qquad
       C_z=\frac{(z+r-1)\log z}{z-1}.
\]
At each arrival increase the incident counters by the largest common nonnegative integer number of steps leaving their total price at most one. Skip an edge if its current price is already at least one. An increment of \(j\) steps accepts \(j/L\).

\place{D}\startresult{Proposition 2}
This rule achieves at every prefix a fraction at least \(1/C_z-1/L\) of the fractional optimum. A pass uses \(O(r)\) price additions and \(O(\log(2L))\) comparisons per request after the table is formed, with one counter per vertex. A direct rational implementation takes \(O(L\log M+\log(2r))\) bits per intermediate price integer for numerator and denominator of \(v\) at most \(M\).
\end{statement}
\place{Dp}\begin{proof}
Interpolate the table by \(p(x)=(z^x-1)/(z-1)\). During every accepted interval the total derivative on the request is at most \(C_z\), by the calculation in \S2. If its price at stopping is below one, the continuous point of price one is less than one step away. Thus its price is at least \(1-C_z/L\). For \(L>C_z\) divide all final prices by this factor to obtain a dual cover. For \(L\le C_z\) the assertion is trivial. The decision to take \(j\) steps is the comparison \(v^j\sum_{i\in e}v^{k_i}\le z-1+|e|\), where \(k_i\) are the current counters and \(j\le L-\max k_i\). Binary search and clearing denominators give the stated bounds, with one multiplication per comparison. Taking \(v\) just above \(z_r^{1/L}\) on a mesh of size \(L^{-2}\) gives \(C_z=C_r+O_r(L^{-2})\) by stationarity.
\end{proof}

For an exact a posteriori certificate one can divide the final price sum by the least final edge price if this is positive. The minimum of the prices recorded when each edge was last processed is a one-pass lower bound on that least price. The stream can contain an arbitrary nonlinear ranking of the requests. Sorting or generating it is a separate cost.

\secx{10}{Joint fitting with a correction chosen after observation}{slope}
The point of the online rule for a joint decision is that the possible fitting functions and the complete data table can both be too large to list. We give a case in which a second optimization is performed \emph{inside} the random score, after the observations are known.

Let a column supply a record \((x_i,s_i,a_i)\), where \(s_i\in\R,\ a_i\in\R^b\). A common function \(h\) may satisfy any directed difference constraints
\(h(x)-h(y)\le d(x,y)\)
on its domain, where \(d\) is finite, zero on the diagonal and satisfies the triangle inequality. Take the class of all functions satisfying these constraints. Define the error
\[
    D=\inf_{\beta\in K,h}\max_i |s_i-a_i^\top\beta-h(x_i)|           \tag{33}
\]
for a nonempty convex \(K\subseteq\R^b\).

\newpage \place{fit}\startresult{Proposition 3}
A strict upper event for (33) can be certified by at most \(2(b+1)\) records. In fact \(D\) is the maximum of the same errors on all subsets of at most that size. Thus on finite marginal data Corollary 1 gives the fraction \(c_{2(b+1)}\), independent of the number of columns, of the dimension of \(x_i\), and of the number of possible functions. The error over a single subset may itself require optimization.
\end{statement}
\place{fitp}\begin{proof}
At fixed \(\beta\), put \(z_i=s_i-a_i^\top\beta\). The error of the best \(h\) is
\[
           \tfrac12\max_{i,j}(z_i-z_j-d(x_i,x_j))_+.              \tag{34}
\]
Necessity follows by subtraction. For sufficiency with error \(\epsilon\) use \(h(x)=\min_j(z_j+\epsilon+d(x,x_j))\), which satisfies the inequalities and the bounds at the observations. Thus error at most \(\epsilon\) is tested by half-spaces in \(\beta\) intersected with \(K\). If \(\epsilon<D\), at most \(b+1\) of these sets already have empty intersection by Helly's theorem. Their inequalities use at most \(2(b+1)\) records. Let \(\epsilon\uparrow D\) and retain a recurring subset. This proves the assertion without assuming attainment of the infimum over \(K\).
\end{proof}

\smallheading{Matrix observations.}
As a concrete example take positive definite \(d_0\)-by-\(d_0\) matrices. For \(1\le j\le d_0\), use
\[
 d_j(X,Y)=\frac1j\sum_{i=1}^j\log\lambda_i(Y^{-1/2}XY^{-1/2}),
\]
in decreasing eigenvalue order. This is the supremum of \(h_V(X)-h_V(Y)\) for \(h_V(X)=j^{-1}\log\det(V^* X V)\), \(V\) of column rank \(j\), by whitening \(Y\) and using the maximum determinant of a compression. This last fact follows by expanding the determinant in an eigenbasis via Cauchy--Binet. The support functions use just the exterior powers of the measurements. Taking a supremum of differences proves the triangle inequality. The readout class in (33) permits all functions respecting these sharp pair bounds, including their arbitrary finite minima, maxima and translations.

\smallheading{Generating a stream for one fitted slope.}
Take \(b=1,\ K=\R\), with \(a_i=i\) the level number, starting at zero. For an observed pair \(j>i\), put
\[
   u_{ji}=\tfrac12(s_j-s_i-d(x_j,x_i)),\qquad
   v_{ji}=\tfrac12(s_i-s_j-d(x_i,x_j)),\qquad t_{ji}=j-i .
\]
Writing \(b'=\beta/2\), these impose errors \(u_{ji}-t_{ji}b'\) and \(v_{ji}+t_{ji}b'\). Intersecting all the permitted intervals for \(b'\) in (34) gives exactly
\[
           D=\max_{P,Q}\left(\frac{t_Q u_P+t_P v_Q}{t_P+t_Q}\right)_+ .        \tag{35}
\]
The ordered pair of index pairs \(P,Q\) may share an index. Its records must then agree on that index. The two decisions \(h\) and \(\beta\) are common across the realized table.

For fixed \(P,Q\) and fixed records at the common indices, the remaining choices form a rectangle of sums of two individual lists. Sort the lists decreasingly. A heap stores the leading sum of each remaining rectangle. Split a popped rectangle along its longer side until a singleton is obtained. Discard any rectangle of nonpositive leading sum. It is also safe to discard a rectangle for which the charges on the shared atoms plus the minimum remaining charge on each of the two separate lists reach the covering threshold. Indeed every covered witness stays covered. This generates exactly the positive updates of an ordered walk up to tie order, without enumerating all completions. The charge test may be implemented by a scan. Its cost depends on the visited rectangles and their side lengths.

For separate unit capacities the following integer variant avoids reevaluating the real exponential. Take \(L=65\,536\), \(A=1\,632\,307\), \(B=10^6 L\), \(K_0=10^9\), and
\[
 y_0=0,\quad y_{i+1}=y_i+K_0+\lfloor A y_i/B\rfloor,\qquad T=y_L .
\]
Here an atom has unit capacity and the mass of a word in these units is divided by the number of equiprobable atoms in a column. Accept equal counter steps to the first sum of incident prices at least \(T\), using binary search. At each step before the crossing, the total increment is at most \(4K_0+AT/B\). A counter reaching \(L\) suffices. Thus at every prefix the achieved fraction is at least
\[
         \frac{T}{L(4K_0+AT/B)}
          =\frac{165236853108099000000}{531861271986321754393}
          =0.3106766027\ldots .                                    \tag{36}
\]
As soon as this fraction of total probability is assigned, every later threshold is covered by that mass alone. A final update can be clipped at the total probability budget. In the following experiment this last clipping was unnecessary. Complete the unused marginals as in Corollary 1.

\smallheading{Measured instance.}
We used only the post-fit record of the CAVE data in the author's Joint 1.15.0 experiments. At each of nine levels keep the uniform marginal on sixteen held scenes, retaining the measurement and response within a level. Permit every dependence between levels. For the recorded residual Gram of order \(69\) and its width \(w\), divide its first and last diagonal blocks of order \(23\) by \(w\), obtaining \(U,V\). Use the measurement \(U+10^{-6}(\tr U/23)I\) and target \(\log(\tr V/23)\). The earlier comparison of this record allowed no slope. Here each full realization is refitted as in (33). We use separate streams for the indicated spectral indices.
\[
\begin{array}{c|r r r}
\toprule
j &\text{Heap removals}&\text{Accepted witnesses}&
                   \text{Mass in units of }1/(16L)\\
\midrule
 1&2\,159&106&327\,282\\
 8&7\,727&118&328\,483\\
16&9\,591&194&326\,187\\
23&10\,427&187&327\,509\\
\bottomrule
\end{array}
\]
Each problem has \(16^9\) joint words and \(51\,618\,816\) candidate pair combinations before taking positive parts or pruning. The calculation begins with \(18\,036\) rectangles including singletons. The table counts heap removals, not individual arithmetic operations. The certificate (36) uses integer updates on the recorded witness scores, with \(u,v\) rounded to millionths before (35). This rounding changes (35) by at most half a millionth relative to the computed floating-point pair values. For a lower bound on the unrounded strict upper event at \(t\), use the rounded event at \(t+0.5\cdot10^{-6}\) and the unrounded specialist at \(t+10^{-6}\). An independent direct enumeration of all compatible pair combinations checked that every witness down through the final accepted score is covered by the integer prices after processing that score, including ties. There were \(2769,13705,12762,24239\) such combinations, in table order. The eigenvalue computations are numerical. The accompanying file \texttt{pairs.json} fixes every rounded input to the integer calculation. In a second evaluation six retained directed scores at $j=23$ changed by at most four units of $10^{-6}$. All accepted vertex sets, assigned masses and counts in the table agreed. No training, maximization over the different \(j\)'s or claim of optimality of these particular laws is involved.

\Needspace{27\baselineskip}\section*{Open question}\label{question}
\noindent\textit{For fixed \(r\ge3\), what is the sharp order of \(O_r^{\rm int}(N)-c_r\) as \(N\to\infty\)?}

The first accepted edge forces a gain of order \(1/N\). The random removal construction loses order \(N^{-2/3}\), from a balance between the mesh of the removal ranks and the squared rate of change of the active population. It leaves open whether this loss is intrinsic to the information available at arrival.

\section*{Acknowledgments}
The author used ChatGPT for mathematical exploration, proof development, literature searches and preparation of this manuscript.


\begin{thebibliography}{99}\label{references}\raggedright
\bibitem{TU} T. Tr\"obst and R. Udwani, \emph{Almost tight bounds for online hypergraph matching}, \href{https://arxiv.org/abs/2402.08775}{arXiv:2402.08775}.
\bibitem{HJPSZ} D. Hathcock, B. Jin, K. Patton, S. Sarkar and M. Zlatin, \emph{The online submodular assignment problem}, \href{https://arxiv.org/abs/2401.06981}{arXiv:2401.06981}.
\bibitem{Wajc} D. Wajc, \emph{Asymptotically tight fractional online matching under edge arrivals}, \href{https://arxiv.org/abs/2608.23350}{arXiv:2608.23350}.
\bibitem{KMPS} T. Kesselheim, M. Molinaro, K. Patton and S. Singla, \emph{Online algorithms via minimax and posterior matching}, \href{https://arxiv.org/abs/2608.01616}{arXiv:2608.01616}.
\bibitem{BSS} D. B. Brown, J. E. Smith and P. Sun, \emph{Information relaxations and duality in stochastic dynamic programs}, Oper. Res. \textbf{58} (2010), 785--801.
\bibitem{VW} V. Vovk and R. Wang, \emph{Combining \(p\)-values via averaging}, \href{https://arxiv.org/abs/1212.4966}{arXiv:1212.4966}.
\bibitem{BLLW} J. Blanchet, H. Lam, Y. Liu and R. Wang, \emph{Convolution bounds on quantile aggregation}, \href{https://arxiv.org/abs/2007.09320}{arXiv:2007.09320}.
\bibitem{Hoe} W. Hoeffding, \emph{Probability inequalities for sums of bounded random variables}, J. Amer. Statist. Assoc. \textbf{58} (1963), 13--30.
\end{thebibliography}
\end{document}